\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Synchronized width and case rank}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Synchronized Algebraic Width, Case Rank, and the Power of Clause Exchange},
  pdfkeywords={proof complexity, polynomial calculus, clause exchange, size-degree tradeoffs, decision tree rank}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\I}{C_{\mathrm{int}}}
\newcommand{\Cse}{C_{\mathrm{case}}}
\newcommand{\Hy}{C_{\mathrm{hyb}}}
\newcommand{\lam}{\lambda_S}
\newcommand{\kap}{\kappa_S}
\newcommand{\sfld}[1]{\lambda_{\{#1\}}}
\newcommand{\restr}[2]{#1\!\upharpoonright_{#2}}
\newcommand{\hl}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\allowdisplaybreaks[2]
\begin{document}
\title{Synchronized Algebraic Width, Case Rank,\\[2pt]
and the Power of Clause Exchange}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Can a decision tree replace clause exchange between algebraic provers
over different finite fields? We compare three ways of using polynomial
calculus with resolution. In a pure case proof each leaf chooses one
field. In a flat proof the fields exchange Boolean clauses, each with a
fully charged certificate. A hybrid proof permits both operations.
We associate synchronized algebraic width to the flat and hybrid models,
and case-rank width to the pure case model. For an inconsistent CNF of
bounded clause width on \(n\) bits, the minimum cost \(s\) and the
corresponding width \(w\) satisfy
\[
       c\,w^2/n\le\log(2+s)\le C\,w\log(en/w).
\]
Thus exponential cost is equivalent to linear width in each model.
The exchange lower bound allows messages of arbitrary width.
For a family of disjunctions of modular flow formulas, one
batch of bounded-width clauses suffices at polynomial cost. Every pure
case proof costs \(\exp(\Theta(n))\), and every polynomial-cost hybrid
proof must mention \(\Omega(n)\) distinct bits in its messages.
\end{abstract}


\section{Introduction}

Take two contradictory formulas \(A\) and \(B\) on disjoint variables.
Suppose that \(A\) has a short refutation modulo two and \(B\) has one
modulo three. Present \(A\vee B\) in conjunctive normal form (CNF), using
every clause \(C\vee D\) with \(C\in A\) and \(D\in B\).
A prover working modulo two can certify any clause \(D\) of \(B\).
Indeed, falsifying \(D\) exposes all of \(A\). After receiving these
clauses a second prover can refute \(B\) modulo three. No choices of the
first prover depend on the messages of the second.

Could a decision tree achieve the same effect by asking questions about
the input variables and choosing a field separately at each leaf?
The distinction matters even when the tree may adapt to every previous
answer. In Section~\ref{sec:application} we exhibit bounded-width
formulas on which one batch suffices, whereas every such tree incurs
exponential total cost, including its leaf proofs.

We study polynomial calculus with resolution (PCR) over a fixed nonempty
finite set \(S\) of finite fields. A field may publish a clause only by
paying for a PCR refutation under its falsifying assignment. The public
statement is a Boolean exclusion, so the receiving field never has to
interpret a coefficient from the sending field. Write \(\I(F;S)\) for
the minimum cost of a sequence of such certificates ending in the empty
clause, and \(\Cse(F;S)\) for minimum pure case cost. The two measures
count all proof lines and all their expanded monomial occurrences.
A hybrid proof, of minimum cost \(\Hy(F;S)\), may also publish clauses
inside a branch for use by its descendants.

\subsection{Two tests for short proofs}

For each field we form a space of consequences of bounded degree on the
finite product of the variable domains. If one field proves that a local
tuple is impossible, we add its indicator to every field's space. The
least detecting degree is the \emph{synchronized algebraic width}
\(\lam(F)\). In the case model we turn synchronization off. At budget
\(d\), a branch may stop if some individual field detects the restricted
formula at degree \(d\). Write \(R_{S,d}(F)\) for the least Strahler rank
of a decision tree ending at such branches. The \emph{case-rank width}
\(\kap(F)\) is the least \(d\) with \(R_{S,d}(F)\le d\).

\begin{theorem}[Two widths for three proof models]\label{thm:main}
Fix a clause-width bound \(r\ge1\) and a nonempty finite set \(S\) of
finite fields. Let \(F\) be an inconsistent CNF on \(n\ge r\) bits with
clauses of width at most \(r\). For each of the following pairs
\[
\begin{array}{lll}
 \text{Model}&\text{Minimum cost }s&\text{Width }w\\ \midrule
 \text{Flat exchange}&\I(F;S)&\lam(F)\\
 \text{Hybrid}&\Hy(F;S)&\lam(F)\\
 \text{Pure cases}&\Cse(F;S)&\kap(F)
\end{array}
\]
there are constants \(c,C>0\) depending only on \(r,S\) such that
\begin{equation}\label{eq:master}
 c\,w^2/n\ \le\ \log(2+s)\ \le\ C\,w\log(en/w).
\end{equation}
Consequently, along any such family with \(n\to\infty\),
\[
 s=\exp(\Theta(n))\ \Longleftrightarrow\ w=\Omega(n),
 \qquad
 \log(2+s)=o(n)\ \Longleftrightarrow\ w=o(n).
\]
\end{theorem}

The estimates are proved in Sections~\ref{sec:compile}--\ref{sec:cases}.
In particular, subexponential exchange cost and exponential pure case
cost occur together exactly when \(\lam=o(n)\) and \(\kap=\Omega(n)\).
Bounded \(\lam\) suffices for polynomial exchange cost. The weaker
condition \(\lam=o(n)\) gives only a subexponential upper bound here.
The equivalences do not require the normalized widths to have limits.
The bounds measure proof cost. Reading an input of length \(N\) can
still take time proportional to \(N\).

\hl{Where width enters} For a fixed \(d\) the synchronized test consists
of finite linear algebra. It also constructs certificates. A proof of
small total cost can use long monomials and long clauses. We condition
all of them at once, using only the local tuples left by the synchronized
test. A common indicator of the chosen partial assignment lets us reason
in the original spaces. A second indicator accounts for the temporary
assumptions in each certificate. Lemma~\ref{lem:pruning} explains the
quadratic numerator in the lower bound.

\hl{Communication} Section~\ref{sec:communication} bounds the case rank
in terms of the union of the bits mentioned by a transcript. This bound
applies even to messages sent at different nodes of a hybrid proof.
The example in Section~\ref{sec:application} attains the resulting
linear order of growth in both the number of bits and the number of
transmitted literals.

\subsection{Relation to prior work}

Polynomial calculus and its bounded-degree proof search originate with
Clegg, Edmonds and Impagliazzo~\cite{CEI}. We use the twin variables of
PCR~\cite{ABRW}. The classical size--degree bound of Impagliazzo,
Pudl\'ak and Sgall~\cite{IPS} and its PCR formulation
\cite{MN} motivate the scale \(w^2/n\). Lagarde et al.~\cite{LNSS}
study the cost of imposing a degree bound. Our conversion also allows
the replacement proof to be larger. Hakoniemi~\cite{Hak} gives proof
search over prescribed monomial sets and projects a refutation of a
conjunction on disjoint variables onto one component. Our projection
in Section~\ref{sec:application} concerns a disjunction and takes account
of the field chosen at each leaf.

Atserias and Ochremiak~\cite{AO} analyze bounded local substitutions
in algebraic proofs. Their single-field simulation controls the cost
in terms of the original degree and size. Theorem~\ref{thm:transport}
instead assumes local validity on the surviving source tables and
bounds cost from below without a degree hypothesis on the target proof.

Compatible partial assignments are central to local consistency and
its refinements~\cite{DO,OC}.
Conneryd, Ghannane and Pang~\cite{CGP} obtain consistent local maps
from a pseudo-reduction by testing which monomials have nonzero images.
Here an exclusion in any field is imposed in all fields, and we need
an exact test for every local function on the resulting common tables.

The rank of a binary decision tree, its relation to leaf count and
its game characterization are classical~\cite{DM}. The asymmetric
Prover--Delayer game has been used to characterize tree-like resolution
size~\cite{BGL}. We use these facts with a degree-dependent stopping
condition and include the short proofs to specify the cost conventions.

For fixed \(d\), the rank minimization is the closed-tree instance of
Kullmann's oracle-based DPL-tree height~\cite[Definitions 4.1--4.2
and Theorem 4.3]{Kul}, with the class accepted by the single-field
stopping test as the oracle. The analogous leaf minimization is a
backdoor-tree problem in the sense of Samer and Szeider~\cite{SS}.
We vary this oracle with the degree, balance the two resources, and
charge the refutation at every leaf.

Zhuk's singleton algorithms~\cite{Zhuk} combine modular affine tests and
delete excluded values. Our messages are tuple exclusions backed by PCR
certificates. We study the cost of the entire sequence. For the
application, we build on characteristic-dependent degree bounds
\cite{BGIP,AR} and combinations of modular systems~\cite{BG,LP}.
In particular, Lichter and Pago~\cite{LP} encode a disjunction of
constraint problems. Conneryd et al.~\cite{CGP} observe that the
two-characteristic construction of Lichter and Pago yields a linear
degree lower bound over each fixed field by restriction. A different issue arises
when the field is chosen \emph{after} the queries. In
Proposition~\ref{prop:product} we project a tree for the clausewise
disjunction onto one component using only fields assigned to that
component, without increasing rank or total cost.

\section{Proofs, restrictions and costs}\label{sec:model}

We use natural logarithms unless a base is indicated. A clause is a set
of literals with no complementary pair. Discard tautologies and
remove repeated literals within each clause. The length \(N\) counts variables, clauses and
literal occurrences. Repeated copies of an input clause are interchangeable
as premises. Unused input clauses incur no proof cost. A restriction \(\rho\) deletes satisfied clauses
and deletes false literals in the remaining clauses.

\subsection{Certificates in one field}

For every Boolean bit \(x\) use two formal variables \(x,\bar x\) and
the axioms
\[
 x^2-x=0,\qquad \bar x^2-\bar x=0,\qquad x+\bar x-1=0.
\]
For \(\ell=x\) put \(z_\ell=\bar x\), and for \(\ell=\neg x\) put
\(z_\ell=x\). Clause \(C\) supplies \(P_C=\prod_{\ell\in C}z_\ell=0\).
In particular \(P_\square=1\) for the empty clause \(\square\).
A PCR line \(f\) represents \(f=0\). Besides premises, PCR over \(K\)
allows
\[
 f,g\longmapsto af+bg\quad(a,b\in K),\qquad
 f\longmapsto zf\quad(z\text{ a single formal variable}).
\]
A refutation ends in \(1\). Its cost is the sum, over all written lines
including used premises, of one plus the number of nonzero monomials in
the expanded line. Lines may be reused. Powers contribute to total degree.
Multiplication is formal, with no automatic reduction by Boolean
identities. The cost of a monomial is independent of its degree. Index lengths
enter only the running times.

A certificate for \(C\) refutes the available premises together with
the unit clauses falsifying the literals of \(C\). For example, a
certificate for \(x\vee\neg y\) assumes \(\neg x\) and \(y\).
Publishing \(C\) costs its certificate plus \(1+|C|\). A later use
pays for the premise line, without copying its entire certificate.
We call a PCR refutation in one field with no further publications
a \emph{native} refutation.

\subsection{Three ways to use several fields}

\begin{definition}\label{def:mechanisms}
Query only unassigned input bits. No auxiliary bits are introduced. Take the minimum cost in each of the following models,
with value \(+\infty\) if no proof exists.
\begin{enumerate}
\item A \emph{flat proof} is a sequence of publications ending in
\(\square\). For each, a field in \(S\) may use the input and strictly
earlier clauses. Its cost is the sum of all publication costs. The minimum
is \(\I(F;S)\). A batch consists of clauses certified without using
one another. The final \(\square\) is charged but does not count as a batch.
\item A \emph{pure case proof} is a binary decision tree. At every leaf
one field refutes the restricted input directly. The field may depend
on the leaf. Count the nodes and the sum of the leaf refutation costs.
The minimum is \(\Cse(F;S)\).
\item A \emph{hybrid proof} also allows a list of publications at each
node. Use the restricted input, the restricted ancestor clauses and the
earlier clauses at that node. Local clauses concern the remaining bits.
Each leaf ends with a single-field refutation. Charge nodes, publications
and leaf proofs. The minimum is \(\Hy(F;S)\).
\end{enumerate}
\end{definition}

The rules are sound by induction. For completeness, for each assignment
multiply some violated clause monomial by the remaining factors to
obtain the full assignment indicator as a zero line. Combining pairs
of extensions by the complement axioms gives \(1\). The same calculation
derives any polynomial on a fixed number of bits that vanishes on
all assignments satisfying a fixed local constraint, at constant cost
for fixed degree. Indeed, reduce by the Boolean and complement axioms
and expand in full assignment indicators.

\begin{lemma}[Restriction and flattening]\label{lem:flat}
Restricting a native PCR refutation does not increase its cost or degree.
Moreover
\[
 \Hy(F;S)\le 1+\min\{\I(F;S),\Cse(F;S)\},\qquad
 \I(F;S)\le O\bigl((2+\Hy(F;S))^3\bigr).
\]
\end{lemma}
\begin{proof}
Substitute the assigned Boolean values for the corresponding pairs.
A premise becomes a restricted premise or zero. Multiplication by a
constant gives zero or repeats a line. Drop zero lines and use scalar
multiples when necessary. Neither the number of terms nor the degree
can increase.

A flat proof can use the root alone, taking its last certificate as the
leaf proof. A pure tree needs no publications. For the converse take a
hybrid proof of cost \(s\).

\hl{Bounding the widths of used premises}
This step allows even inputs with unbounded clause width. Among the
degrees \(1,\ldots,s\), some \(m\) is absent from all monomial
occurrences in the PCR lines, since at most \(s\) terms occur and
at least one of them is constant. Truncate every line to degrees below \(m\).
Linear combinations commute with truncation. In a multiplication
\(f\mapsto zf\), a term of degree \(m-1\) in \(f\) would produce a
degree-\(m\) term, since distinct formal monomials remain distinct.
Thus the multiplication also commutes with truncation. Clause premises
are monomials, and a Boolean or twin axiom has terms in consecutive
degrees. Each premise therefore stays intact or disappears. Drop zero
lines as above. Each remaining premise clause has width below \(m\).
Every publication still incurs its full charge.

\hl{Restoring the paths}
Let \(G_\rho\) be the disjunction of the literals made false by the path
\(\rho\), one per queried bit. At that node publish \(G_\rho\vee C\) for
each local publication \(C\). Its falsifying units impose both \(\rho\)
and the temporary assumptions for \(C\). Every used restricted input or ancestor
premise can be recovered from the original or guarded one. To remove a
factor \(z\) made one, use \(z-1=0\), obtained from a unit and the
complement axiom. Multiply by \(M\) one variable at a time and subtract
from \(zM=0\) to obtain \(M=0\). Satisfied premises need no line.
This allows the original local certificate to be replayed.

Process the publications before the children. At a leaf certify
\(G_\rho\). At a query \(x\), after both children have been processed,
their guards are \(G_\rho\vee x\) and \(G_\rho\vee\neg x\).
Under the units for \(G_\rho\) these give contradictory units. Thus
\(G_\rho\) can be certified in any one field. The root guard is empty.

A path has length at most \(s\). Before restriction a used input clause
has width at most \(m+s\), and each guarded clause has width at most
\(2s\). Removing \(O(s)\) factors costs \(O(s^2)\) per premise since each
removal takes \(O(s)\) lines of constant monomial count. This applies to
\(O(s)\) written premises and child guards in total. Each local proof is
replayed once and the guarded clauses cost \(O(s^2)\) to write.
\end{proof}

Flattening can increase public width, volume and the number of batches.
We use it only for cost comparisons.

\section{Synchronized algebraic width}\label{sec:spaces}

\hl{Coordinates and the direct encoding}
Let \(F\) consist of relations of arity at most \(r\) on coordinates
\(E\), where \(n=|E|\) and \(1\le |D_i|\le D\) for their domains
\(D_i\). Throughout, \(D,r,S\) are fixed. The relations are given by
their local tables. Put \(\Omega=\prod_{i\in E}D_i\) and
\(D_U=\prod_{i\in U}D_i\). For \(a\in D_U\) let
\[
 e_{U,a}=\prod_{i\in U}[x_i=a_i],\qquad e_{\varnothing,\varnothing}=1.
\]
The direct one-hot encoding uses a bit \(x_{i,b}\) for each value,
an at-least-one clause and pairwise at-most-one clauses at each
coordinate. Every forbidden tuple gives the clause
\(\bigvee_{i\in U}\neg x_{i,a_i}\).
For Boolean CNFs use the given bit itself with value indicators \(x\)
and \(\bar x\). A clause forbids precisely its falsifying tuple.
We always use the actual encoding when measuring proof cost, and \(N\)
includes its bits. Empty scopes are allowed, with a forbidden empty
tuple represented by \(1\).

Write \(R_{K,d}\) for the span in \(K^\Omega\) of functions depending
on at most \(d\) coordinates. Call this filtration parameter
\emph{support degree}. A sum in \(R_{K,d}\) may involve every
coordinate. For instance, \(\sum_i x_i\) on Boolean bits belongs to
\(R_{K,1}\). In contrast, saying that a function is \emph{local on}
\(U\) means it depends only on \(x|_U\). We will need this distinction
for proof lines and messages.

Choose one reference value at each coordinate. The constant and the
nonreference indicators form a basis in one coordinate, over any
field. Tensoring these bases shows that the products of nonreference
indicators on at most \(d\) distinct coordinates form a basis of
\(R_{K,d}\). In particular
\begin{equation}\label{eq:dimension}
 \dim R_{K,d}=\sum_{|U|\le d}\prod_{i\in U}(|D_i|-1)
 \ \le\ T_d=\sum_{j=0}^{\min(d,n)}\binom nj D^j.
\end{equation}
The same \(T_d\) bounds the number of tuple indicators of this
radius. For \(1\le d\le n\), \(\log T_d=O(d\log(en/d))\).
For \(d\ge n\) use the full space, also when a restriction leaves
fewer than \(r\) variables.

\begin{definition}[Synchronized closure]\label{def:width}
At integer level \(d\ge r\) take the least family of subspaces
\(W_{K,d}\subseteq R_{K,d}\), \(K\in S\), with the following properties.
\begin{enumerate}
\item Each forbidden tuple indicator of \(F\) lies in every space.
\item If \(f\in W_{K,d}\), \(z=[x_i=b]\) and \(zf\in R_{K,d}\), then
\(zf\in W_{K,d}\).
\item If \(e_{U,a}\in W_{K,d}\) and \(|U|\le d\), then
\(e_{U,a}\in W_{L,d}\) for every \(L\in S\).
\end{enumerate}
All identities are evaluated on the entire product \(\Omega\).
A level detects if a space contains \(1\). Define \(\lam(F)\) to be
the least detecting level, or \(+\infty\) if there is none.
Keep the baseline \(r\) fixed when comparing inputs and restrictions.
\end{definition}

The multiplication test is performed on the product after cancellation.
Only tuple exclusions enter rule (iii). A linear relation over one
field need not hold over another.

\begin{lemma}[Local zero test]\label{lem:zero}
The closure exists, is monotone in the level and in the field list
on common fields, and can be computed in time polynomial in \(N,n,T_d\).
If detection fails, the sets
\[
 C_d(U)=\{a\in D_U:e_{U,a}\notin W_{K,d}\},\qquad |U|\le d,
\]
are independent of \(K\), nonempty and projective:
\(\pi_U C_d(V)=C_d(U)\) for \(U\subseteq V\), \(|V|\le d\).
They obey the input constraints on their scopes. For every \(f\)
local on \(U\), \(|U|\le d\),
\begin{equation}\label{eq:zero}
 f\in W_{K,d}\quad\Longleftrightarrow\quad f|_{C_d(U)}=0 .
\end{equation}
At the full level \(d=\max(r,n)\), detection is equivalent to
inconsistency.
\end{lemma}

\begin{proof}
Intersections preserve the rules. Equivalently, start from the
forbidden rows and repeatedly enlarge the spans by rules (ii) and
(iii). For a factor \(z\), write the matrix of multiplication into
\(R_{K,d+1}\). Restrict it to a basis of the current space and take
the kernel of the rows of degree \(d+1\). Adjoin the images of a
basis of this kernel. This considers all linear combinations whose
products return to the budget. Test the tuple indicators for membership
and transfer them. There are at most \(|S|T_d\) strict dimension
increases, and \(T_{d+1}\le(1+nD)T_d\). A sweep with no increase
finishes the procedure. Every operation remains available at larger
levels or with more fields.

Rule (iii) gives common tables. An empty table would give \(1\) by
summing all its indicators. An excluded tuple has every extension
excluded by multiplication within the larger scope. Conversely the
extension indicators sum to the original one. This proves projectivity.
A local function vanishing on the surviving tuples is a linear
combination of excluded indicators. For the reverse implication multiply
\(f\) by the factors of any surviving \(e_{U,a}\). All intermediate
functions are local on \(U\). The result \(f(a)e_{U,a}\) forces
\(f(a)=0\).

A satisfying assignment annihilates all generators, and the evaluation
kernels satisfy the three rules. If there is no satisfying assignment,
each complete tuple extends a forbidden one. At full level their
indicators therefore belong to the closure and sum to \(1\).
\end{proof}

\begin{proposition}[Finite obstruction]\label{prop:obstruction}
Nondetection is equivalent to the existence of a family
\(V_K\subseteq R_{K,d}\) of subspaces satisfying the three rules
and excluding \(1\). Each such family satisfies the local zero test
for its own tables. The least family \(W_{K,d}\) has the largest
tables among all such families. Moreover, for \(f\in V_K\cap R_{K,b}\)
and \(g\) local on at most \(a\) coordinates,
\begin{equation}\label{eq:mult}
 a+b\le d\quad\Longrightarrow\quad gf\in V_K .
\end{equation}
\end{proposition}
\begin{proof}
Minimality gives \(W_{K,d}\subseteq V_K\), and the least family
itself suffices in the other direction. The table argument above used
only the three rules and exclusion of \(1\). For~\eqref{eq:mult}, expand
\(g\) in tuple indicators and multiply by their factors successively.
Each intermediate product stays within the level.
\end{proof}

\begin{lemma}[Restriction]\label{lem:restriction}
If level \(d\) detects \(F\), it detects every restriction obtained by
fixing coordinates. For a Boolean CNF these are ordinary bit restrictions.
\end{lemma}
\begin{proof}
Evaluation at fixed coordinates is multiplicative and preserves the
filtration. Take the inverse image of each restricted closure inside
\(R_{K,d}\). A tuple indicator restricts to zero or to a tuple
indicator, and a multiplier to a constant or to an available multiplier.
The inverse images therefore satisfy all three rules and contain the
original closure. The constant \(1\) maps to \(1\).
\end{proof}

\section{Compiling the test and comparing degrees}\label{sec:compile}

Let \(\Delta_S(F)\) be the least possible maximum of the formal PCR
degrees in a flat proof and the widths of all its public clauses.
Use width zero if no nonfinal clause is sent. For relational inputs
the proof acts on the direct encoding, while \(\lam\) counts the
original coordinates.

\begin{theorem}[Compilation and degree comparison]\label{thm:compile}
If level \(d\), \(r\le d\le n\), detects \(F\), then a flat proof with
message widths at most \(d\) and PCR degree at most \(d+O_D(1)\)
can be found with
\begin{equation}\label{eq:compile}
 \text{proof cost}\ \le\ \exp\bigl(O(d\log(en/d))\bigr).
\end{equation}
The running time has the same bound up to a factor \((2+N)^{O(1)}\).
For inconsistent direct inputs,
\begin{equation}\label{eq:comparison}
 \lam(F)\le\max\{r,2\Delta_S(F)\},\qquad
 \Delta_S(F)\le\lam(F)+O_D(1).
\end{equation}
For Boolean CNFs the additive allowance in the upper bounds can be
taken to be one. With one field the construction needs no publications
before the final refutation.
\end{theorem}

\begin{proof}
\hl{Input size and proof cost}
Retain one copy of each forbidden tuple. On Boolean inputs, each
distinct clause corresponds to one such tuple. There are at most
\(T_d\) tuples, and the direct encoding adds only \(O_D(n)\) domain
clauses. After this scan the effective length is \(O_{D,r}(T_d)\)
since \(d\ge1\) and \(T_d\ge n\). A proof using these premises uses
the very same lines on the original input.

\hl{Representatives} Represent a nonreference indicator by its bit,
and the reference indicator by one minus the sum of the nonreference
bits at that coordinate. The exactly-one clauses yield the sum equation
and the pairwise zero products in constant degree and cost by the local
calculation in Section~\ref{sec:model}. In the Boolean convention use
\(x\) for value one and \(1-x\) for value zero. For any tuple on at
most \(d\) coordinates one can pass between the literal product and
its canonical expansion. Replace a reference factor using its linear
identity multiplied by the other factors. Expand any preceding
replacements term by term. At most \(D^d\) terms arise, and the
degree is bounded by \(d+O_D(1)\), including the derivations of the
identities. This works in either direction.

\hl{Linear closure} Maintain formal derivations of a basis of each
current space. For a product operation, the kernel calculation in
Lemma~\ref{lem:zero} first specifies a linear combination of the basis.
Derive it and multiply by the required bit, or by the linear expression
for a reference value using separate variable multiplications and a
linear combination. Reduce each same-coordinate product by idempotence
or by pairwise exclusion. Each correction follows by multiplying a
fixed local identity by the remaining monomial and adding a scalar
multiple to the line. Products of support degree \(d+1\) on distinct
coordinates cancel because the chosen vector was in the kernel.
Independence of the tensor basis makes this literal coefficient
cancellation in the formal representative. No semantic inference is
needed. In the Boolean case the only reductions are \(x^2=x\) and the
twin identity, so degree \(d+1\) suffices.

\hl{Publications} When a tuple is first to be transferred, the sending
field derives its indicator as a zero line. Publish the clause excluding
the tuple. For its certificate, replay the required native prefix,
using only the input and previous publications, and append the
falsifying units. They set each indicator factor to one. From
\(z_1-1,\ldots,z_j-1\) derive \(z_1\cdots z_j-1\) by repeated
multiplication and addition. Subtracting this from the zero line gives
\(1\). The empty tuple already gives a refutation. In another field the
clause supplies the literal product as a premise, so the receiving
field can use its own canonical expansion.

There are at most \(|S|T_d\) independent basis insertions and at most
\(T_d\) different tuple publications. Generate a chronological list of
native operations with the earlier messages treated as premises.
Replaying these prefixes once per publication does not recursively copy
the proofs of the premises. Each insertion and its expanded intermediate
lines cost a polynomial in \(T_d\), by~\eqref{eq:dimension} and
\(D^{\min(d,n)}\le T_d\). This proves~\eqref{eq:compile} and the upper
degree bound. If \(n<r\), use the full space at \(d=r\), with tuples
of size at most \(n\). The argument also certifies excluded tuples
without detection of \(1\).

\hl{From a proof to the closure} Suppose a proof has joint bound \(q\).
Work at \(d=\max(r,2q)\). There is nothing to prove if \(d\ge n\).
Evaluate the original bits and their twins as actual indicators and
complements on \(\Omega\). In a certificate for \(C\), let \(g\)
be the evaluated \(P_C\). It is Boolean and local on at most \(q\)
coordinates. Write \([L]\) for the function of a line \(L\).
We show in the sending field that
\[
                       g[L]\in W_{K,d}.
\]
An input or earlier public premise used as a line has degree at most
\(q\). Its image is already in the space by the input rule, the
one-hot identities, or induction over certificates. Apply~\eqref{eq:mult}.
The falsifying units are killed by \(g\), and Boolean identities
evaluate to zero. Linear combinations pass through \(g\).
For multiplication by an indicator both the old and the new guarded
lines lie in \(R_{K,d}\), so rule (ii) applies. For multiplication by
a complement \(1-z\), the product by \(z\) is the difference of the
old and new guarded functions and hence is in the budget. Apply the
rule to \(z\) and subtract. This avoids a further degree allowance.

At the final line of this certificate we obtain \(g\in W_{K,d}\).
If the level has not detected, the local zero test transfers this
Boolean function to every other field. For \(C=\square\) it gives
\(1\), a contradiction. This proves the first inequality
of~\eqref{eq:comparison}.
\end{proof}

\begin{corollary}[Native degree]\label{cor:native}
For an inconsistent Boolean CNF let \(\delta_K(F)\) be the minimum degree of a PCR
refutation over \(K\) without intermediate publications. Then
\[
 \sfld{K}(F)\le\max\{r,\delta_K(F)\},\qquad
 \delta_K(F)\le\sfld{K}(F)+1.
\]
\end{corollary}
\begin{proof}
The direct induction in Theorem~\ref{thm:compile} now has \(g=1\)
on every line. The reverse direction is single-field compilation.
When fewer than \(r\) variables remain, full-space compilation uses
at most \(r+1\) degrees.
\end{proof}

Thus synchronized width is uniformly bounded exactly when each input
has a flat proof with a common constant bound on the PCR degree of
every certificate and the width of every message. Such proofs can be
constructed in polynomial time. A single field working alone need
not achieve bounded degree, as Section~\ref{sec:application} illustrates.

\section{A size lower bound with unrestricted messages}\label{sec:lower}

A small proof may use a very wide clause. We choose one partial
assignment that reduces the supports of all monomials, including the
ones representing messages. For a Boolean input one may read the
argument with one patch per bit, \(B=n\) and \(k=1\). The more general
form lets different target bits depend on overlapping sets of source
coordinates.

\subsection{Conditional sampling on overlapping sets}

Let \(C(U)\subseteq D_U\) be nonempty projective tables through radius
\(d\). A \emph{patch} is a subset of at most \(k\) coordinates, where
\(k\ge1\). Take a list of \(B\ge1\) distinct patches. Represent each
target bit by a Boolean function on one patch, and its formal twin
by the complement on that same patch. A patch may carry many bits.
For a chosen \(a\in C(J)\), the possible tuples on a patch \(P\) are
\[
 A_P(J,a)=\{u|_P:u\in C(J\cup P),\ u|_J=a\}.
\]
These sets are nonempty within the radius. They can only shrink as
the compatible assignment grows. Map the tuples on \(P\setminus J\)
into the projection of \(A_P(J,a)\) onto \(P\setminus J\), fixing
every tuple there. Such a retraction exists by sending all remaining
tuples to a fixed allowed one. Reattach the fixed coordinates and
evaluate the bit functions. Use one retraction for each patch and
call this Boolean substitution \(\sigma\). It extends multiplicatively
and linearly in each field. The substituted functions may be viewed
on \(\Omega\), independent of \(J\).

\begin{lemma}[Simultaneous pruning]\label{lem:pruning}
Let \(t,h\ge1\) be integers with \(kt+k\le d\). For any list of \(M\)
monomials in the target bits and their twins, if
\begin{equation}\label{eq:pruning}
                 M\exp(-th/(BD^k))<1 ,
\end{equation}
there are \(J,a,\sigma\) as above, \(|J|\le kt\), such that every
listed monomial becomes zero or depends on at most \(k(h-1)\) free
coordinates. The conclusion is automatic if \(h>B\).
\end{lemma}
\begin{proof}
Begin with the empty assignment. For \(t\) steps choose a patch
uniformly with replacement and extend to its new coordinates by a
uniformly chosen member of \(A_P(J,a)\). Thenceforth the values on
the selected patch are fixed. Projectivity supplies an extension after
every history, and at most \(kt\) coordinates are fixed.

A monomial is dead once a factor is constantly zero on the possible
values of its patch. A patch is active for a live monomial if a factor
there takes both values. Death is permanent and the number of active
patches cannot increase. If a live monomial has at least \(h\) active
patches, the next patch is active with conditional probability at least
\(h/B\). At least one of the at most \(D^k\) possible patch values
kills a chosen nonconstant factor there. Consequently the probability
that this monomial stays live with at least \(h\) active patches is at
most
\[
 (1-h/(BD^k))^t\le\exp(-th/(BD^k))
\]
when \(h\le B\). No independence between patch values is used.
A union bound gives one choice for all monomials. After retraction a
dead factor is identically zero. Every inactive factor of a live
monomial is identically one. The remaining patches cover at most
\(k(h-1)\) coordinates.
\end{proof}

\subsection{Keeping the original closure}

\begin{theorem}[Transport of the size lower bound]\label{thm:transport}
Fix \(D,r,k,a_0,S\). Let \(F\) be an inconsistent source instance of
arity at most \(r\), put \(w=\lam(F)\), and let \(T\) be a target CNF
with an interpretation on \(B\) patches as above. For
\[
 w-1\ge d_0=\max\{r,32k,16(a_0+k)\}
\]
require the following local validity at level \(d=w-1\). For each
input clause of \(T\) there is a set \(U\), \(|U|\le a_0\), containing
the patches of its nonconstant bits, on which the interpreted false
indicator vanishes on \(C_d(U)\). Then, with constants depending only
on the fixed parameters,
\begin{align}
 \log(2+\I(T;S))&\ge c w^2/B, \label{eq:transfer}\\
 \log(2+\Hy(T;S))&\ge c' w^2/B. \label{eq:hybrid}
\end{align}
For \(w-1<d_0\) the estimates hold
without a validity hypothesis. Infinite costs are allowed.
\end{theorem}

\begin{proof}
A bounded \(w\) is covered by reducing the constants since \(B\ge1\).
Otherwise fix \(d=w-1\), write \(W_K=W_{K,d}\) and \(C=C_d\).
Take a flat proof of cost \(s\). List every monomial occurrence of
every line of its certificates and the false monomial of every
publication, including \(\square\). The list has at most \(2s\)
entries. Set
\[
 t=\lfloor d/(4k)\rfloor,\qquad h=\lfloor d/(16k)\rfloor,\qquad b=kh .
\]
Then \(b\ge a_0\), \(kt+k\le d\), \(kt+2b+k\le d\), and
\(th\ge d^2/(256k^2)\).

Suppose \(2s\exp(-th/(BD^k))<1\). Lemma~\ref{lem:pruning} gives one
substitution for the entire proof. Set \(e=e_{J,a}\).
By choice of \(a\), \(e\notin W_K\) for every \(K\).
Every substituted line belongs to \(R_{K,b}\), since each of its terms
is local on at most \(b\) coordinates. The sets of coordinates for
different terms may differ. Every substituted clause monomial on the
list is itself a Boolean function local on at most \(b\) coordinates.

\hl{Input premises} For a target clause axiom \(L\) the product
\(e\sigma(L)\) is local on \(J\cup U\). On \(C(J\cup U)\) it is zero
when \(e=0\). When \(e=1\), the tuple projects on each relevant patch
into \(A_P(J,a)\). Every retraction fixes that value. Thus local
validity gives zero again. Retractions on overlapping patches need
agree only on these compatible tuples. The local zero test now gives
\(e\sigma(L)\in W_K\). Boolean and complement identities hold everywhere.

\hl{One certificate} For the next clause \(C'\) put \(g=\sigma(P_{C'})\).
Assume inductively that \(e\sigma(P_{C''})\in W_{K'}\) for every earlier
publication \(C''\) and all \(K'\in S\). In the sending field \(K\)
we claim that every line \(L\) in the certificate satisfies
\begin{equation}\label{eq:two-guards}
                  eg\sigma(L)\in W_K\cap R_{K,|J|+2b}.
\end{equation}
For the input and earlier premises apply~\eqref{eq:mult} with \(g\).
The temporary falsifying units are annihilated by \(g\). The assertion
respects linear combinations. In a multiplication step the substituted
symbol depends on at most \(k\) coordinates, so~\eqref{eq:mult} applies
at the temporary budget \(|J|+2b+k\le d\). The conclusion line was
itself on the list term by term. Thus its guarded image again has
support degree at most \(|J|+2b\). There is no cumulative increase
along the derivation.

\hl{Crossing fields} The final line yields \(eg\in W_K\).
This product is a single local Boolean function on at most \(|J|+b\)
coordinates. By~\eqref{eq:zero} it vanishes on the common table, and
the same test puts it in every other \(W_{K'}\). This closes the induction
over publications. At the empty clause \(g=1\), contradicting
\(e\notin W_K\). The spaces used in this argument were the original
ones throughout. We never need a nondetection statement about a new
conditioned instance.

Consequently \(\log(2s)\ge th/(BD^k)\). When \(h>B\) the same
argument precludes any finite proof. The estimate for \(th\) and
\(\log(2+s)\ge\frac12\log(2s)\) prove~\eqref{eq:transfer}.
Lemma~\ref{lem:flat} gives~\eqref{eq:hybrid}.
\end{proof}

\begin{corollary}[Direct inputs]\label{cor:direct}
For inconsistent direct inputs on \(n\ge r\) coordinates,
\eqref{eq:master} holds for flat and hybrid costs with \(w=\lam(F)\).
Either type of proof of cost \(s\) can be replaced by a flat proof
with joint degree and width \(O(1+\sqrt{n\log(2+s)})\).
\end{corollary}
\begin{proof}
Use the \(n\) singleton patches with the original coordinate predicates,
\(k=1\) and \(a_0=r\). Exactly-one clauses are identities on legal
coordinate values, and every other input clause holds on the
corresponding table. Theorem~\ref{thm:transport} gives both lower
bounds. Theorem~\ref{thm:compile} gives the flat upper bound, and
Lemma~\ref{lem:flat} gives the hybrid one. Invert the lower bound
and compile at the least detecting level to get the replacement.
\end{proof}

For the replacement cost use~\eqref{eq:compile} with
\(d=\min\{n,\lceil C_0(1+\sqrt{n\log(2+s)})\rceil\}\) for a sufficiently
large constant. The function \(x\log(en/x)\) is nondecreasing up to
\(n\). For \(s=n^{O(1)}\) this yields cost
\(\exp(O(\sqrt n\,\log^{3/2}(2+n)))\).

\section{Case rank and the cost of a decision tree}\label{sec:cases}

Here \(F\) is a contradictory CNF on \(n\ge r\) original Boolean
bits. All restrictions retain the same arity baseline \(r\).
For an encoded finite-domain input one uses its actual indicator bits,
including the exactly-one clauses, and the encoded width bound. Querying
a bit need not determine a whole domain value. A partial bit assignment
inconsistent with the encoding simply leaves a contradictory restriction.

\subsection{The stopping rule and its two profiles}

At budget \(d\ge r\) a partial assignment \(\rho\) is terminal if
\begin{equation}\label{eq:stop}
             \min_{K\in S}\sfld{K}(\restr F\rho)\le d .
\end{equation}
No exchange is allowed in this test. A complete assignment is terminal.
By Lemma~\ref{lem:restriction}, every extension of a terminal
assignment is terminal as well.

We use the Strahler rank, which measures balanced branching.
The rank of a leaf is zero. An internal node with child ranks \(a,b\)
has rank
\[
 \tau(a,b)=\max\{a,b,1+\min(a,b)\}.
\]
Thus equal child ranks increase by one, and unequal ranks give the
larger rank. A long chain with a leaf at every split has rank one.
Write \(R_{S,d}(\rho)\) and \(L_{S,d}(\rho)\) for minimum
rank and minimum leaf count among trees that start at \(\rho\) and
stop at terminal assignments. At a terminal assignment the values are
\(0,1\). Otherwise, suppressing subscripts and writing \(\rho ib\)
for the extension setting bit \(i\) to \(b\), we have
\begin{align}
 R(\rho)&=\min_i\tau(R(\rho i0),R(\rho i1)),\label{eq:rank}\\
 L(\rho)&=\min_i\bigl(L(\rho i0)+L(\rho i1)\bigr),\label{eq:leaves}
\end{align}
where \(i\) ranges over unassigned bits. The root values are denoted by
\(R_{S,d}(F),L_{S,d}(F)\). The two minima may use different trees.
Both are nonincreasing in \(d\) and in the set of available fields.

\begin{definition}[Case-rank width]\label{def:kappa}
Set
\[
 \kap(F)=\min\{d\in[r,n]:R_{S,d}(F)\le d\}
         =\min_{r\le d\le n}\max\{d,R_{S,d}(F)\}.
\]
The second equality follows by increasing a proposed budget to the
maximum on the right. If \(n<r\) use \(\kap(F)=r\).
\end{definition}

\begin{lemma}[Rank, leaves and games]\label{lem:rank}
For every \(d\ge r\),
\begin{equation}\label{eq:leafbound}
       2^{R_{S,d}(F)}\le L_{S,d}(F)
        \le\sum_{j=0}^{R_{S,d}(F)}\binom nj .
\end{equation}
In the Prover--Delayer game with stopping rule~\eqref{eq:stop}, Prover
queries an unassigned bit. Delayer may fix it for zero points or let
Prover choose and score one point. The value is \(R_{S,d}(F)\). If
Delayer instead offers probabilities \(p_0,p_1\) summing to one and
scores \(-\log_2 p_b\) on Prover's choice \(b\) of positive probability,
the value is \(\log_2 L_{S,d}(F)\).
\end{lemma}
\begin{proof}
A tree of rank \(a\) has at least \(2^a\) leaves by induction. In a
nontrivial tree of rank at most \(a\), one child has rank at most
\(a-1\), the other at most \(a\). Pascal's identity and induction on
the depth bound the leaf count by \(\sum_{j\le a}\binom nj\) for
depth at most \(n\). Apply the lower estimate to a leaf-minimizing
tree and the upper estimate to a rank-minimizing tree.

Delayer maximizes and Prover minimizes. For child values \(a,b\)
the integer game gives the maximum of \(\max(a,b)\) and \(1+\min(a,b)\).
For child leaf counts \(l_0,l_1\) the best choice of probabilities is
\(p_b=l_b/(l_0+l_1)\). Indeed some positive \(p_b\) must satisfy
\(l_b/p_b\le l_0+l_1\), and these probabilities attain equality
on both branches. Backward induction gives the two recurrences.
\end{proof}

\hl{Deciding a fixed threshold}
Computing all profiles by traversing the partial assignment cube takes
exponential time in general. For the decision \(R_{S,d}(F)\le a\)
one can use the oracle-tree reduction of Kullmann~\cite{Kul}.
At a nonterminal node with \(a=0\) reject. Otherwise find any query
with a child of rank at most \(a-1\) by recursive tests. If none exists,
reject. If found, retain its witness and continue on the other child
with budget \(a\). This greedy choice is safe. Restricting a witnessing
tree to any bit value preserves terminality and cannot increase rank.
Thus if the current budget was feasible, the other child still meets
it. Conversely the two successful witnesses combine within the budget.
There are at most \(n\) successive queries at a given budget and at
most \(2n\) lower-budget tests per query. With Lemma~\ref{lem:zero} this
gives time \((2+n)^{O(a+d)}(2+N)^{O(1)}\), in particular polynomial
time for every fixed threshold on \(\kap\).

\subsection{Charged leaf proofs}

Let \(\Upsilon_S(F)\) be the minimum over pure case proofs of the
larger of the rank and the maximum PCR degree at a leaf.

\begin{theorem}[Case profiles]\label{thm:case}
For \(r\le d\le n\), put \(L=L_{S,d}(F)\) and \(s=\Cse(F;S)\). Then
\begin{align}
 \log(2+s)&\ge c\min\{d^2/n,\log(2+L)\},\label{eq:profilelo}\\
 \log(2+s)&\le C d\log(en/d)+\log L .
 \label{eq:profilehi}
\end{align}
In addition,
\begin{equation}\label{eq:upsilon}
 \kap(F)\le\max\{r,\Upsilon_S(F)\},\qquad
 \Upsilon_S(F)\le\kap(F)+1 .
\end{equation}
\end{theorem}
\begin{proof}
If every leaf of the proof passes~\eqref{eq:stop}, it has at least
\(L\) leaves. Otherwise at a failing leaf even the field \(K\) of
its certificate has width greater than \(d\). The remaining number
\(m\) of bits must exceed \(d\). The certificate alone, with a unit
charge added for the empty clause, is a flat proof over \(\{K\}\).
Corollary~\ref{cor:direct} gives a lower bound on its logarithmic
cost of order at least \(d^2/m\ge d^2/n\). Absorbing the unit charge
proves~\eqref{eq:profilelo}.

For the converse take a tree with \(L\) leaves. At each leaf choose a
passing field and apply native compilation. If there are fewer than
\(d\) bits, use the full space there. All dimensions are bounded by
the original \(T_d\). Summing the costs and the \(2L-1\) tree nodes
gives~\eqref{eq:profilehi}. A proof attaining \(\Upsilon_S(F)=q\)
has terminal leaves at \(\max(r,q)\) by Corollary~\ref{cor:native}
and rank at most \(q\). This gives the first part
of~\eqref{eq:upsilon}, trivially if \(q>n\). Conversely choose a
rank-minimizing tree at \(d=\kap(F)\) and compile its leaves at degree
at most \(d+1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Corollary~\ref{cor:direct} covers flat and hybrid proofs. For the case
bounds put \(k=\kap(F)\). If \(k>r\), minimality gives
\(R_{S,k-1}(F)\ge k\). Thus \(L_{S,k-1}(F)\ge2^k\).
Taking \(d=k-1\) in~\eqref{eq:profilelo} gives the required lower bound
since \(k\le n\). For \(k=r\) a fixed constant suffices. For the
upper bound take \(d=k\) in~\eqref{eq:profilehi} and apply
\eqref{eq:leafbound} with rank at most \(k\).

Divide the bounds by \(n\).
The function \(x\log(e/x)\) tends to zero as \(x\downarrow0\).
If \(w=o(n)\), the upper bound gives subexponential cost. Conversely
subexponential cost implies \(w=o(n)\) by the lower bound.
Linear width gives exponential cost by both bounds. If width is not
\(\Omega(n)\), some subsequence has \(w/n\to0\), precluding an
exponential lower bound on the full family.
\end{proof}

Inverting the lower bound and applying~\eqref{eq:upsilon} replaces
a pure case proof of cost \(s\) by one with rank and leaf degree
\(O(1+\sqrt{n\log(2+s)})\). The construction uses the original bits.
Its cost is bounded by the upper estimate at the corresponding capped
budget, with constants adjusted.

\begin{example}[A small stopping calculation]\label{ex:graph}
Take the graph with vertices \(u_i,v_i\), \(i\in\mathbb Z/10\mathbb Z\),
and edges \(u_i u_{i+1}\), \(u_i v_i\), \(v_i v_{i+3}\).
There is one bit per edge. Require odd parity at \(u_0\) and even
parity elsewhere, forbidding each wrong tuple by a clause. The
sum of the equations modulo two gives a contradiction. Each vertex
equation is already in the level-three space over \(\F_2\), by expansion
in its forbidden tuple indicators. With \(r=3\), exact elimination gives
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Fields & \(\lam\) & \(R_{S,3}\) & \(L_{S,3}\) & \(\kap\)\\
\midrule
\(\{\F_2\}\) & 3 & 0 & 1 & 3\\
\(\{\F_3\}\) & 4 & 2 & 4 & 3\\
\(\{\F_2,\F_3\}\) & 3 & 0 & 1 & 3\\
\bottomrule
\end{tabular}
\end{center}
Here is a procedure to reproduce the nontrivial row. Use squarefree
monomials \(x_U\) of degree at most three, with \(\dim R_{\F_3,3}=4526\).
Start with the expanded forbidden indicators. For each bit \(i\), take
the subspace of the current span with zero coefficients on all triples
omitting \(i\). Multiply its basis by \(x_i\), replacing \(x_i^2\)
by \(x_i\), and adjoin the images. Multiplication by \(1-x_i\) follows
by subtraction. Iterate to constant rank. The resulting dimension is
\(2900\) and \(1\) is absent. Repeating at degree four gives detection.
At degree three none of the \(60\) one-bit restrictions detects, while
all four restrictions to \(u_0u_1,u_5u_6\) do. Both children of every
possible first query must therefore branch again. Four leaves and rank
two are necessary, and these two queries attain both minima.
The \(\lam\) column reports closure levels. Corollary~\ref{cor:native}
allows a one-degree overhead in formal PCR. No general estimate depends
on this computation.
\end{example}

\section{How many bits must appear in messages?}\label{sec:communication}

Count every publication at every node of a hybrid proof. In a flat
proof omit only the final empty clause. The \emph{support} of the
transcript is the set of distinct original bits mentioned in these
clauses. Write \(v\) for its size. The \emph{literal volume} is the sum
of their widths, counting repetitions across messages. Queries and
internal lines of certificates contribute to cost but not to support.

\begin{proposition}[Communication support]\label{prop:support}
For a flat or hybrid proof of cost \(s\) on \(n\ge r\) bits, set
\[
 d_s=\min\{n,\lceil C_0(1+\sqrt{n\log(2+s)})\rceil\}
\]
with \(C_0\) sufficiently large for the fixed width bound and fields,
so \(d_s\ge r\). Then
\begin{align}
 \Cse(F;S)&\le 2^v O(2+s),\label{eq:support-cost}\\
 R_{S,d_s}(F)&\le v+\lceil\log_2(2+s)\rceil.\label{eq:support-rank}
\end{align}
For a flat proof the last bound improves to \(v\). If \(\kap(F)>d_s\),
the right side of~\eqref{eq:support-rank} is at least \(\kap(F)\).
\end{proposition}
\begin{proof}
Branch first on the \(v\) bits. For each assignment to them, restrict
the whole tree and remove queries now answered. Every publication on
a surviving path has a fixed truth value. Delete true ones. At the
first false publication on the path, stop and use its restricted
certificate as a leaf refutation. Its earlier public premises were
true, and the temporary units are satisfied. If no such publication
occurs, retain the original leaf refutation. A flat list has just one
residual leaf, possibly using its final certificate. By
Lemma~\ref{lem:flat}, the residual case proof costs \(O(2+s)\)
per assignment, proving~\eqref{eq:support-cost}.

Each residual leaf has a native certificate of cost at most \(s\).
Corollary~\ref{cor:direct} for that field shows that its restriction
passes the test at \(d_s\), including the full-space case. Each residual
tree has at most \(2+s\) leaves and hence rank at most
\(\log_2(2+s)\). Attaching the trees below \(v\) complete query levels
adds at most \(v\) to the maximum rank. In the flat case the residual
rank is zero. Finally if \(k=\kap(F)>d_s\), then
\(R_{S,d_s}(F)\ge R_{S,k-1}(F)\ge k\).
\end{proof}

If \(\kap(F)=\Omega(n)\) and an exchanging or hybrid proof has
polynomial cost, its public support and literal volume must both be
\(\Omega(n)\). At width at most \(b\ge1\), at least \(\Omega(n/b)\)
messages of positive width are then necessary. This conclusion concerns the
union over the whole proof, with no assertion that every branch has
large communication.

\section{One batch versus arbitrary case splits}\label{sec:application}

We return to the disjunction in the introduction. A restriction can
separate the two components for a fixed field. For a tree that chooses
fields adaptively, the key step is to extract a proof of one component
from the entire tree.

\subsection{Lifting a branch and separating two sets of variables}

The next lemma uses the asymmetric branch argument of Clegg,
Edmonds and Impagliazzo~\cite{CEI} and Impagliazzo, Pudl\'ak and
Sgall~\cite{IPS}. We check that the lift respects tuple transfer.

\begin{lemma}[One level per unit of rank]\label{lem:lift}
For a contradictory Boolean CNF \(H\) and \(d\ge r\),
\[
             \lam(H)\le d+R_{S,d}(H).
\]
In particular \(\lam(H)\le2\kap(H)\).
\end{lemma}
\begin{proof}
Use induction on a terminal tree. At a leaf one field suffices.
At a node of rank \(a\ge1\) set \(l=d+a\). One child has rank at
most \(a-1\) and the other at most \(a\). Write \(g\) for the indicator
of the first branch value. By induction the first child detects at
\(l-1\). Lift each of its consequences \(f\) to \(gf\) in the parent's
level-\(l\) spaces. For an unchanged input multiply by \(g\).
For a shortened input with word \(P\) the parent has \(gP\)
already. A multiplication step lifts since its guarded result is in
\(R_{K,l}\), and a tuple indicator times \(g\) is a tuple indicator.
Hence the lift gives \(g\) in all the parent's spaces.

The other child detects at \(l\). Replay it without a guard.
For a shortened premise \(P\), the parent has \((1-g)P\) and derives
\(gP\) from \(g\), using \(1+\deg P\le r\) for this clause word.
Their sum gives \(P\). Unchanged premises and all subsequent
operations are available at level \(l\). Thus the parent detects.
Taking the rank minimum and then \(d=\kap(H)\) proves both claims.
\end{proof}

For disjoint contradictory CNFs \(A,B\) put
\[
 A\lor B=\{C\vee D:C\in A,\ D\in B\}.
\]
Use a common baseline \(r\) at least the largest width of these formulas.
Write \(S=S_A\mathbin{\dot\cup}S_B\) with two nonempty parts.

\begin{proposition}[Projection of a disjunction tree]\label{prop:product}
Any pure case proof of \(A\lor B\) over \(S\) yields a pure case proof
of \(A\) over \(S_A\) or of \(B\) over \(S_B\), with no increase in
rank, leaf count or cost. Separately, a tree satisfying the stopping test
at \(d\ge r\) projects to a tree satisfying that test on one component
at the same level, with no increase in rank or leaf count. Thus
\begin{align}
 \Cse(A\lor B;S)&\ge
       \min\{\Cse(A;S_A),\Cse(B;S_B)\},\label{eq:cost-product}\\
 R_{S,d}(A\lor B)&\ge
       \min\{R_{S_A,d}(A),R_{S_B,d}(B)\},\label{eq:product}\\
 \kap(A\lor B)&\ge\tfrac12
       \min\{\lambda_{S_A}(A),\lambda_{S_B}(B)\}.\label{eq:kprod}
\end{align}
\end{proposition}
\begin{proof}
At each node we extract a tree for one component under the current
restriction of its own bits. The restricted input is still the
clausewise disjunction of the two restricted components.

At a leaf choose its proof field, or a field witnessing the stopping
test. Suppose it lies in \(S_A\). Fix all remaining bits of \(B\)
arbitrarily. Some clause of \(B\) is false, so the surviving formula
is exactly the restricted \(A\), up to repetitions. Restrict the leaf
proof by Lemma~\ref{lem:flat}, or preserve the stopping test by
Lemma~\ref{lem:restriction}. A field in \(S_B\) gives the other case.

At a query in \(A\), first extract trees from both children. If either
tree is for \(B\), keep it alone, since the query did not change the
restriction on \(B\). Otherwise keep the query and both extracted
\(A\)-trees. The rule at a query in \(B\) is symmetric. Discarding a
branch or combining the two projected children never increases the
original cost or leaf count. Rank cannot increase either, by monotonicity
of \(\tau\) and the fact that it dominates each argument.

Taking minima gives~\eqref{eq:cost-product} and~\eqref{eq:product}.
At \(d=\kap(A\lor B)\) one component has rank at most \(d\).
Lemma~\ref{lem:lift} proves~\eqref{eq:kprod}.
\end{proof}

\subsection{A characteristic-specific component}

We give the degree argument to specify exactly which Boolean encoding
is used. It is a character version of the familiar lower bound for
Tseitin constraints in a nonmatching characteristic~\cite{BGIP,AR,MN}.

Take an infinite family of connected graphs \(G=(V,E)\) of bounded
degree with uniform edge expansion \(\eta>0\), so that
\(|\partial U|\ge\eta |U|\) when \(|U|\le |V|/2\). Such families
exist~\cite{HLW}. Write \(m=|V|\). Orient the edges and let \(H\)
be the vertex-by-edge signed incidence matrix. Over \(\F_p\), where
\(p\) is a fixed prime, impose
\begin{equation}\label{eq:flow}
                 Hx=b,\qquad \sum_{v\in V} b_v=1 .
\end{equation}
One can take charge one at a single vertex. Let \(A_p(G)\) be the
one-hot Boolean CNF for these constraints. It has \(\Theta(m)\)
bits and \(O(m)\) clauses of constant width. Each edge value has its
own bit. We measure width on these bits as Boolean coordinates, with
a fixed baseline at least the encoded clause width.

\begin{lemma}[Modular component]\label{lem:flow}
The CNF \(A_p(G)\) has a polynomial-cost constant-degree native
refutation in characteristic \(p\). In every other fixed field \(K\)
its Boolean width \(\sfld{K}(A_p(G))\) is \(\Omega(m)\).
\end{lemma}
\begin{proof}
In characteristic \(p\), replace an edge value by
\(\sum_{a\in\F_p}a x_{e,a}\). Each vertex equation follows by the
constant-size local calculation of Section~\ref{sec:model}. Summing
the equations cancels every edge and yields a nonzero constant.

Suppose \({\rm char}(K)\ne p\). Work in an extension \(K'\) containing
a primitive \(p\)-th root \(\omega\) of unity. Evaluate the Boolean
bits as their true indicators on \(\F_p^E\). The functions
\[
 \chi_\alpha(x)=\omega^{\langle\alpha,x\rangle},
                    \qquad\alpha\in\F_p^E,
\]
form a basis over \(K'\) by character orthogonality, since \(p\) is
invertible. Functions of specified edges expand in characters supported
on those edges. Thus the evaluation of Boolean \(R_{K,d}\) lies in
the span of characters of support at most \(d\), even if several
bits refer to the same edge.

Choose \(d=\lfloor\epsilon m\rfloor\) with \(\epsilon>0\) small enough
that \(2(d+1)<\eta m/4\) for all sufficiently large \(m\). Assume also
that \(d\) exceeds the fixed clause and vertex degree bounds. On
exponents of support at most \(d+1\) identify \(\alpha,\beta\) when
\(\alpha-\beta=H^{\mathsf T}u\) for a vertex vector \(u\).
Such a vector is unique up to addition of a constant because \(G\)
is connected. It has a unique normalization \(u_{\alpha\beta}\)
supported on fewer than \(m/4\) vertices. Indeed, delete the at most
\(2(d+1)\) edges on which the difference is nonzero. A remaining
component has more than \(3m/4\) vertices. Otherwise either one component
or a union of components has between \(m/4\) and \(3m/4\) vertices,
contradicting expansion. The vector is constant on the large component,
and we subtract that value. For three equivalent exponents,
\[
       u_{\alpha\beta}+u_{\beta\gamma}=u_{\alpha\gamma}.
\]
The difference of the two sides is constant, and the union of the
three supports misses a vertex.

Choose one representative \(\alpha_A\) per class and define a linear
map into the space with basis \(\{v_A\}\) by
\[
 Q(\chi_\alpha)=
      \omega^{\langle u_{\alpha\alpha_A},b\rangle}v_A
                 \qquad(\alpha\in A).
\]
It has \(Q(1)\ne0\). If a combination of characters supported on at
most \(d\) edges per term lies in the kernel, so does its product with
any one-edge character. Indeed, translating the terms present in one
class sends them into a single class at level \(d+1\), preserving all
pairwise differences. The
displayed identity for the normalized vectors preserves the ratios
of the weights within each class. Its zero sum therefore remains zero.
By linearity the same holds for any function of one edge. The extra
level \(d+1\) accounts for the intermediate product.

Let \(V_K\) consist of the Boolean functions in \(R_{K,d}\) whose
evaluation is killed by \(Q\). This is a \(K\)-subspace and excludes
\(1\). The preceding argument proves rule (ii) of
Definition~\ref{def:width} whenever the Boolean product is in the
budget. Exactly-one violations vanish under evaluation. For a forbidden
tuple at vertex \(v\) let \(f\) be its evaluated indicator and \(a\ne b_v\)
its signed incident sum. Put \(\gamma=H^{\mathsf T}{\bf 1}_v\).
Pointwise \(\chi_\gamma f=\omega^a f\). All characters in \(f\)
and their translates by \(\gamma\) are supported on the incident star.
The normalized difference vector for each such translation is
\({\bf 1}_v\), so \(Q(\chi_\gamma f)=\omega^{b_v}Q(f)\).
The two scalars differ, giving \(Q(f)=0\). This verifies the input
rule. With one field no further transfer is required. By
Proposition~\ref{prop:obstruction}, level \(d\) fails to detect.
\end{proof}

\begin{theorem}[A separation with one batch]\label{thm:separation}
For \(S=\{\F_2,\F_3\}\) there are bounded-width contradictory CNFs
on \(n\) bits of length \(\Theta(n^2)\) such that
\[
 \lam(F)=O(1),\qquad \kap(F)=\Theta(n).
\]
One batch of bounded-width messages followed by a native refutation
has polynomial cost and literal volume \(O(n)\). Pure case cost is
\(\exp(\Theta(n))\), and every polynomial-cost hybrid proof uses
\(\Omega(n)\) distinct public bits and \(\Omega(n)\) public literals.
\end{theorem}
\begin{proof}
Use disjoint bit sets for \(A=A_2(G)\), \(B=A_3(G)\) and take
\(F=A\lor B\). Each factor has \(\Theta(m)\) clauses, including its
edge constraints. No two clause pairs yield the same union. Hence
\(n=\Theta(m)\) and \(N=\Theta(m^2)\). Use a common constant baseline
at least the product clause width. In Proposition~\ref{prop:product}
take \(S_A=\{\F_3\}\) and \(S_B=\{\F_2\}\), the nonmatching fields.
Lemma~\ref{lem:flow} gives the linear case-rank lower bound.

Conversely, for each clause \(D\in B\) certify \(D\) over \(\F_2\)
without other messages. Under its falsifying units, remove the factors
of \(P_D\) from each \(P_C P_D\) as in Lemma~\ref{lem:flat}. This
supplies \(A\) and its matching-characteristic refutation applies.
Charge a separate copy for every \(D\). The number of certificates
is linear, each costs a polynomial, and every degree is bounded by a
constant. The recipient now refutes \(B\) over \(\F_3\).
Theorem~\ref{thm:compile} gives bounded synchronized width. Apply
Theorem~\ref{thm:main} and Proposition~\ref{prop:support} to conclude.
\end{proof}

There is a second way to see the size lower bound. For either
nonmatching singleton field, Lemmas~\ref{lem:flow} and~\ref{lem:lift}
force linear case-rank width on its component. Apply
Theorem~\ref{thm:main} to the components separately and then
\eqref{eq:cost-product}. This argument projects the charged leaf
certificates themselves.

\hl{Scale of the separation} The exponent is linear in the number of bits. The product lists
all pairs of clauses, so the same example has exponent of order
\(\sqrt N\) in its written length. The lower bound charges the entire
case proof. A small tree can still pay for an expensive leaf.

\Needspace{14\baselineskip}
\phantomsection\addcontentsline{toc}{section}{Funding}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\phantomsection\addcontentsline{toc}{section}{AI use declaration}
\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\Needspace{9\baselineskip}
\begingroup\small\linespread{0.97}\selectfont
\phantomsection
\endgroup
\end{document}